\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Exact Fourier--Schur realization and failure of noncommutative restriction},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Mathematics},
  pdfkeywords={Fourier multipliers, Schur multipliers, noncommutative de Leeuw restriction}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Fourier--Schur realization and restriction]{Exact Fourier--Schur realization and failure of noncommutative restriction}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf1}

\newcommand{\VN}{\mathcal L}
\newcommand{\cb}{\mathrm{cb}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\begin{document}
\begin{abstract}
We answer the unrestricted noncommutative de Leeuw restriction question raised by Gonz\'alez-P\'erez, Parcet, P\'erez Garc\'ia and Wang negatively: for \(G=M_d(\R)\rtimes\Gamma\), a closed discrete \(\Gamma\subset\SL_d(\R)\), we realize Herz--Schur multipliers as continuous Fourier multipliers with identical ordinary and completely bounded norms, and identify the exact completely bounded restriction image. For an explicit free rank-two subgroup this yields one continuous symbol violating restriction for every \(1<p<\infty,\ p\ne2\), with local overlap modulus \(3^{-R}\) on word balls of radius \(R\); the natural \(\mathrm{PSL}_2(\Z)\subset\mathrm{PSL}_2(\R)\) pair remains unresolved here.
\end{abstract}
\maketitle

\section{Statements and prior results}
Let $H$ be a unimodular locally compact group, $\VN H$ its group von Neumann algebra, and $\tau_H$ its Plancherel trace. On convolution vectors the Fourier multiplier with symbol $M$ is
\[
 T_M\lambda_H(f)=\lambda_H(Mf).
\]
A bounded continuous symbol belongs to $\mathrm{FM}_{p,\cb}(H)$ if this map extends completely boundedly to $L_p(\VN H,\tau_H)$. For a discrete group $\Gamma$, write
\[
 S_m([a_{t,s}])=[m(ts^{-1})a_{t,s}],\qquad t,s\in\Gamma,
\]
and denote its completely bounded symbol space on $S_p(\ell^2\Gamma)$ by $\mathrm{HS}_{p,\cb}(\Gamma)$. All amplified Schatten norms below use the unnormalized matrix trace. We work with $1<p<\infty$ unless another range is explicitly given.

\begin{theorem}\label{thm:image}
Let $d\ge2$, let $\Gamma$ be a closed discrete subgroup of $\SL_d(\R)$, and put
\[
 G=M_d(\R)\rtimes\Gamma,\qquad
 (v,\gamma)(w,\eta)=(v+\gamma w,\gamma\eta).
\]
For every bounded Schur multiplier $S_m$ on $S_p(\ell^2\Gamma)$, the continuous extension $\widetilde m(v,\gamma)=m(\gamma)$ satisfies
\begin{equation}\label{eq:norms}
 \|T_{\widetilde m}\|=\|S_m\|,\qquad
 \|T_{\widetilde m}\|_{\cb}=\|S_m\|_{\cb},
\end{equation}
where the second identity applies when either side is finite. Moreover,
\begin{equation}\label{eq:quotient}
 \mathrm{FM}_{p,\cb}(G)|_\Gamma=\mathrm{HS}_{p,\cb}(\Gamma),\qquad
 \inf_{M|_\Gamma=m}\|T_M\|_{\cb}=\|S_m\|_{\cb}.
\end{equation}
The infimum is attained by $\widetilde m$.
\end{theorem}

\begin{corollary}\label{cor:failure}
Let
\[
 A=\begin{pmatrix}1&2\\0&1\end{pmatrix},\qquad
 B=\begin{pmatrix}1&0\\2&1\end{pmatrix},\qquad
 \Gamma=\langle A,B\rangle\subset\SL_2(\Z).
\]
Then $\Gamma\simeq\mathbf F_2$, and $G=M_2(\R)\rtimes\Gamma$ is a unimodular second-countable Lie group containing $\{0\}\rtimes\Gamma$ as a closed discrete subgroup. For the single bounded continuous symbol
\begin{equation}\label{eq:phase}
 M(v,\gamma)=i^{|\gamma|},
\end{equation}
$T_M$ is completely bounded on $L_p(\VN G)$ for every $1<p<\infty$, $p\ne2$, whereas $T_{M|_\Gamma}$ is not bounded on $L_p(\VN\Gamma)$.
\end{corollary}

The separation input in this corollary is exactly Theorem~B2 of Gonz\'alez-P\'erez, Parcet, P\'erez Garc\'ia and Wang~\cite{GPPW}; it is not reproved here. Their Section~4.3 raises the unrestricted restriction problem. The new implication is obtained by realizing the Schur operator as an actual ambient Fourier operator. Positive restriction theorems under small almost invariant neighborhood hypotheses are due to Caspers, Parcet, Perrin and Ricard~\cite{CPPR}. The general Fourier-to-Schur estimate used for the converse in \eqref{eq:quotient} is due to Caspers and de la Salle~\cite{CdS}. Thus the construction separates an ambient realization argument from the already established free-group separation.

For the pair in Corollary~\ref{cor:failure}, let $\delta_F$ be the local conjugation-overlap modulus of Caspers, Janssens, Krishnaswamy-Usha and Miaskiwskyi~\cite{CJKM}. Its full definition is recalled in Section~\ref{sec:overlap}.
\begin{theorem}\label{thm:overlap}
For every nonempty finite $F\subset\Gamma$,
\begin{equation}\label{eq:expansion}
 \delta_F=
 \sup_{\substack{U\subset\Gamma\ \mathrm{finite}\\U\ne\varnothing}}
 \frac{|\bigcap_{s\in F}sU|}{|U|}
 =\left(\inf_{\substack{U\subset\Gamma\ \mathrm{finite}\\U\ne\varnothing}}
 \frac{|F^{-1}U|}{|U|}\right)^{-1}.
\end{equation}
Consequently, if $B_R$ is the free word ball of integer radius $R\ge0$, then
\[
 \delta_{B_R}=3^{-R},\qquad c(B_R)=3^{-R/2},\qquad c(\Gamma)=0.
\]
\end{theorem}
The last statement computes the geometric modulus in the published local restriction theorem. It does not identify an optimal multiplier restriction norm with $1/c(B_R)$.

\section{A fundamental domain for the dual action}
Write $V=M_d(\R)$. Multiplication by $\gamma$ acts separately on $d$ columns, so
\[
 \det(\alpha_\gamma)=(\det\gamma)^d=1.
\]
Indeed, for the product $(v,\gamma)(w,\eta)=(v+\gamma w,\gamma\eta)$, left invariance follows by substituting $w'=v+\gamma w$ and reindexing $\eta'=\gamma\eta$ in
\[
 \sum_{\eta\in\Gamma}\int_V f(v+\gamma w,\gamma\eta)dw.
\]
The Jacobian is one. For right multiplication the corresponding sum is $\sum_\eta\int f(w+\eta v,\eta\gamma)dw$; every $w$ substitution is translation and counting measure is right invariant. Thus Lebesgue measure on $V$ times counting measure on $\Gamma$ is both left and right Haar measure on $G$. The group $\Gamma$ is countable because it is discrete in a second-countable space. Hence $G$ is second-countable and is a countable disjoint union of copies of the vector Lie group $V$.

Identify $V^*$ with $V$ using $\langle v,\xi\rangle=\Tr(v^T\xi)$ and the Fourier kernel $e^{-2\pi i\langle v,\xi\rangle}$. The dual action is
\[
 \beta_\gamma\xi=\gamma^{-T}\xi.
\]
Let $X=\GL_d(\R)$. Its complement has Lebesgue measure zero, since the determinant is a nonzero polynomial. The action on $X$ is free. It is proper as well: if $K,L\subset X$ are compact and $\beta_\gamma K\cap L\ne\varnothing$, then
\[
 \gamma^{-T}\in LK^{-1}.
\]
A compact subset of $\GL_d(\R)$ intersects the closed discrete group $\{\gamma^{-T}\}$ in finitely many points.

\begin{lemma}\label{lem:domain}
There is a Borel set $D\subset X$ meeting every orbit exactly once, and the map
\[
 D\times\Gamma\longrightarrow X,\qquad (x,t)\longmapsto\beta_t x
\]
is a measure-space isomorphism for $dx|_D$ times counting measure. The measure of $D$ is positive and $D$ is $\sigma$-finite.
\end{lemma}
\begin{proof}
The function $w(x)=\|x\|_F^2+\|x^{-1}\|_F^2$, with the Frobenius matrix norm, is proper on $X$. Each orbit is closed and locally finite, so $w$ attains its minimum on that orbit, at finitely many points. Choose the lexicographically least matrix among those minima. To make the selection explicit let $x\prec y$ mean lexicographic order on the $d^2$ real entries, and use the set
\[
 D=\bigcap_{\gamma\in\Gamma}\{x:w(x)<w(\beta_\gamma x)
 \ \text{or}\ (w(x)=w(\beta_\gamma x),\ x\preceq\beta_\gamma x)\}.
\]
The order relation is a finite union of intersections of equalities and strict inequalities in coordinate functions; $w$ and the action are continuous. Thus every factor is Borel, and countability gives a Borel $D$. Freeness gives unique $t$ when $\xi=\beta_tx$; uniqueness of the chosen minimum on each orbit gives unique $x$. This is the desired Borel selection. Its image $D$ is equivalently the Borel set of points satisfying these comparisons against all their translates.

The disjoint decomposition $X=\bigsqcup_{t\in\Gamma}\beta_tD$ and invariance of Lebesgue measure show, for nonnegative measurable $h$,
\begin{equation}\label{eq:disintegration}
 \int_Xh(\xi)\,d\xi=\int_D\sum_{t\in\Gamma}h(\beta_tx)\,dx.
\end{equation}
If $D$ were null, $X$ would be a countable union of null sets. Sigma-finiteness is inherited from Lebesgue measure.
\end{proof}

\section{The von Neumann algebra and its exact trace}
The left regular representation is
\[
 [\lambda_G(v,\gamma)f](w,\eta)
 =f(\gamma^{-1}(w-v),\gamma^{-1}\eta).
\]
Partial Fourier transformation in $w$ gives the multiplication character $e^{-2\pi i\langle v,\xi\rangle}$ followed by
\[
 [u_\gamma f](\xi,\eta)
 =f(\beta_{\gamma^{-1}}\xi,\gamma^{-1}\eta).
\]
In detail, in the Fourier kernel one has $\langle v+\gamma w',\xi\rangle=\langle v,\xi\rangle+\langle w',\gamma^T\xi\rangle$, so
\[
 \mathcal F_V(\lambda_G(v,\gamma)f)(\xi,\eta)
 =e^{-2\pi i\langle v,\xi\rangle}\widehat f(\gamma^T\xi,\gamma^{-1}\eta).
\]
The Jacobian is one, and $\gamma^T\xi=\beta_{\gamma^{-1}}\xi$. Now set
\begin{equation}\label{eq:coordinates}
 \xi=\beta_t x,\qquad\eta=tr,\qquad x\in D,\quad t,r\in\Gamma.
\end{equation}
Characters generate the full multiplication algebra $L_\infty(V^*)$. In \eqref{eq:coordinates} this is the algebra of all diagonal fields $a(\beta_t x)$ on the $t$ coordinate. Meanwhile $u_\gamma$ replaces $t$ by $\gamma^{-1}t$ and leaves $r$ unchanged. The $r$ coordinate is only a representation multiplicity.

If $P_t$ is the diagonal projection onto $t$, then $P_tu_{ts^{-1}}$ is the matrix unit $E_{t,s}$ on $\ell^2\Gamma$. For $s,t\in\Gamma$, acting on a vector $h(x,t,r)$,
\[
 (P_tu_{ts^{-1}}h)(x,t',r)=\one_{t'=t}h(x,s,r).
\]
The coordinate $r$ is not affected. Every $a(x) E_{t,s}$, with $a\in L_\infty(D)$, therefore lies in the generated algebra. Finite corner compressions of bounded matrix fields converge strongly to the fields themselves: let finite sets of labels increase to $\Gamma$, then the compressions of a bounded operator by the corresponding projections converge strongly by the norm convergence of the projections on each vector. Conversely, the diagonal and shift generators are themselves measurable matrix fields independent of $r$. Together these two containments give
\begin{equation}\label{eq:algebra}
 \VN G\simeq L_\infty(D)\,\overline\otimes\,B(\ell^2\Gamma).
\end{equation}
For $f\in C_c(G)$ write $a_\gamma=\mathcal F_Vf(\cdot,\gamma)$. After Fourier transformation, convolution is the sum of a diagonal multiplier $a_\gamma(\xi)$ times the shift $u_\gamma$. In coordinates \eqref{eq:coordinates} its action is
\[
 (X_f(x)h)_t=\sum_{\gamma\in\Gamma}a_\gamma(\beta_t x)h_{\gamma^{-1}t}.
\]
For each given $t,s$ the equation $s=\gamma^{-1}t$ has the unique solution $\gamma=ts^{-1}$. Thus its convolution operator has the matrix field
\begin{equation}\label{eq:field}
 (X_f(x))_{t,s}=a_{ts^{-1}}(\beta_tx).
\end{equation}
Therefore
\begin{align}
 \int_D\|X_f(x)\|_{S_2}^2\,dx
 &=\int_D\sum_t\sum_\gamma|a_\gamma(\beta_tx)|^2\,dx\notag\\
 &=\sum_\gamma\int_X|a_\gamma(\xi)|^2\,d\xi
 =\|f\|_{L_2(G)}^2.\label{eq:plancherel}
\end{align}

\begin{proposition}\label{prop:trace}
The isomorphism \eqref{eq:algebra} carries $\tau_G$ to $\int_D\Tr\,dx$. In particular,
\begin{equation}\label{eq:lp}
 L_p(\VN G)\simeq L^p(D;S_p(\ell^2\Gamma)),\qquad 1\le p<\infty,
\end{equation}
isometrically, including every matrix amplification.
\end{proposition}
\begin{proof}
Let $E\subset D$ have finite measure. The projection $\one_EE_{t,t}$ corresponds to the multiplication function $\one_{\beta_tE}$ in the dual coordinates. Its inverse partial Fourier transform is an $L_2(G)$ vector supported at the group coordinate $e$. Left convolution by this vector extends to precisely that bounded projection. The defining Plancherel trace identity for a left-bounded $L_2$ vector gives
\[
 \tau_G(\one_EE_{t,t})=\|\one_{\beta_tE}\|_2^2=|E|.
\]
Approximation by simple functions and normality give the trace on every positive diagonal corner. For arbitrary bounded positive $Y$, traciality and normality then give
\[
 \tau_G(Y)=\sum_t\tau_G(Y^{1/2}P_tY^{1/2})
 =\sum_t\tau_G(P_tYP_t)=\int_D\sum_tY(x)_{t,t}\,dx.
\]
For example, for a finite set $F$ of labels, positive $Y^{1/2}(\sum_{t\in F}P_t)Y^{1/2}$ increases to $Y$ as $F$ increases. Its trace is the sum of the corresponding diagonal-corner traces, and nonnegative convergence identifies the integrated trace. For a positive measurable operator, $Y\wedge m$ increases to $Y$ in spectral order, so normality extends the formula. Apply this to $|Y|^p$: fiberwise functional calculus gives
\[
 \|Y\|_{L_p(\VN G)}^p=\tau_G(|Y|^p)
 =\int_D\Tr(|Y(x)|^p)dx=\int_D\|Y(x)\|_{S_p}^pdx.
\]
Finite-rank fields of finite-measure support approximate in this norm (truncate the norm, support, and finite-dimensional matrix corners). The argument for amplification replaces each scalar corner by a finite matrix corner and uses its unnormalized trace. Thus there is no missing quotient volume in \eqref{eq:lp}.
\end{proof}

\subsection{Coefficient recovery and the common multiplier domain}
The field representation gives a concrete inverse on the finite-matrix core. Let \(J\subset\Gamma\) be finite and let \(Y=(Y_{t,s})_{t,s\in J}\) have bounded measurable entries supported on a measurable set \(E\subset D\) of finite measure. Extend its entries by zero outside \(J\times J\). Define partial Fourier coefficients by
\[
 a_\gamma(\beta_tx)=Y_{t,\gamma^{-1}t}(x),\qquad
 \gamma\in JJ^{-1},\quad t\in\Gamma,\ x\in D,
\]
and set every other coefficient to zero. Uniqueness in Lemma~\ref{lem:domain} ensures this prescription is measurable and well-defined. Moreover,
\[
 \sum_\gamma\|a_\gamma\|_{L^2(V^*)}^2
 =\int_D \sum_t\sum_\gamma|Y_{t,\gamma^{-1}t}(x)|^2dx
 =\int_D\sum_{t,s}|Y_{t,s}(x)|^2dx<\infty.
\]
Fourier inversion in the \(L^2\) sense thus gives \(f\in L^2(G)\), with support in the finite group-coordinate set \(JJ^{-1}\). The convolution action of this left-bounded vector is \(Y(x)\). Indeed the Fourier-side coefficient expression first acts on vectors supported on finitely many \(t,r\) labels and finite-measure subsets of \(D\); on those vectors the sum over \(\gamma\) has finitely many terms and is exactly matrix multiplication by \(Y\). The uniform bound on \(Y\) extends this equality to the full regular representation. This constructs every finite matrix core vector as an actual Plancherel convolution vector, without assuming any discrete subgroup trace inside the ambient group.

The same construction works for \(\mathsf M_l\)-valued entries \(Y_{t,s}\), with
\(\sum_{t,s}\|Y_{t,s}(x)\|_{\mathsf S_2^l}^2\) in place of the scalar square sum. To obtain a dense common domain at level \(l\), first restrict a Bochner field to finite-measure sets \(E_j\uparrow D\) and cut off the set on which its Schatten norm exceeds \(j\). Then compress in both group indices to increasing finite sets \(J_j\uparrow\Gamma\). For each fixed compact operator \(Z\in S_p\), the finite compression \(Q_jZQ_j\) tends to \(Z\) in Schatten norm: approximate \(Z\) by finite-rank operators, apply strong convergence \(Q_j\to I\) to their finitely many left and right singular vectors, and use \(\|Q_j\|\le1\) to control the approximation error. Dominated convergence in the integrated \(p\)-norm now proves density. For a field belonging to both \(L_2\) and \(L_p\), perform these truncations jointly and apply the same argument at exponents \(2,p\). The resulting finite core is dense in both norms. Hence the multiplier action on this core and the Plancherel multiplier action agree under \(L_2\cap L_p\) closure, even when the latter is originally defined only on convolution vectors.

\section{Exact extension and restriction image}
Let $S_m$ be bounded on $S_p(\ell^2\Gamma)$. Since the $\Gamma$ coordinate is discrete, $\widetilde m(v,\gamma)=m(\gamma)$ is continuous. Equations~\eqref{eq:field}--\eqref{eq:lp} identify its Fourier multiplier with
\[
 X(x)\longmapsto S_m(X(x)).
\]
The identity initially holds for convolution vectors in the common $L_2$ core. Finite matrix fields with finite-measure support form a dense subspace of the right side of \eqref{eq:lp}; approximation of their scalar entries in the partial Fourier realization gives the same extension on the common $L_2\cap L_p$ core. Hence it is the indicated Fourier multiplier, not a merely formal embedding of $\VN\Gamma$ into $\VN G$.

For such finite fields, applying $T_{\widetilde m}$ to the convolution coefficient with label $\gamma$ multiplies the $(t,s)$ entry by $m(ts^{-1})$, exactly the Schur multiplier. Its norm is computed by
\[
 \|T_{\widetilde m}Y\|_p^p
 =\int_D\|S_m(Y(x))\|_{S_p}^pdx
 \le \|S_m\|^p\int_D\|Y(x)\|_{S_p}^pdx .
\]
Density extends the resulting bounded operator. Thus $\|T_{\widetilde m}\|\le\|S_m\|$. Conversely, choose a measurable $E\subset D$ with $0<|E|<\infty$ and a finite matrix $a$. Then
\[
 \frac{\|T_{\widetilde m}(\one_Ea)\|_p}{\|\one_Ea\|_p}
 =\frac{|E|^{1/p}\|S_m(a)\|_{S_p}}{|E|^{1/p}\|a\|_{S_p}}.
\]
Taking suprema proves the ordinary norm identity. Replacing $a$ by a matrix in $S_p(\ell^2\Gamma\otimes\C^k)$ and taking the supremum over $k$ proves the completely bounded identity. This proves \eqref{eq:norms}.

For the converse let $M\in\mathrm{FM}_{p,\cb}(G)$. The Fourier-to-Schur theorem of Caspers and de la Salle~\cite[Theorem~4.2]{CdS} gives
\begin{equation}\label{eq:external}
 \|S_{M(gh^{-1})}:S_p(L_2G)\to S_p(L_2G)\|_{\cb}
 \le\|T_M\|_{\cb}.
\end{equation}
The kernel convention here is obtained from the alternative $M(g^{-1}h)$ convention by inversion, which is measure-preserving because $G$ is unimodular.

Fix distinct $t_1,\ldots,t_k\in\Gamma$ and disjoint relatively compact neighborhoods $U_j$ of $(0,t_j)$ with positive measure. Set $e_j=\one_{U_j}/\mu(U_j)^{1/2}$. Embedding $M_k$ using matrix units $|e_i\rangle\langle e_j|$, applying the Schur operator in \eqref{eq:external}, and compressing to their span produces the finite Schur symbol
\begin{equation}\label{eq:average}
 b_{ij}=\frac{1}{\mu(U_i)\mu(U_j)}
 \int_{U_i}\int_{U_j}M(gh^{-1})\,d\mu(h)\,d\mu(g).
\end{equation}
To verify the averaged symbol, let $a=(a_{ij})\in M_k$. The embedded integral kernel is
$\sum_{i,j}a_{ij}e_i(g)\overline{e_j(h)}$. Multiplication by $M(gh^{-1})$ and taking the $(i,j)$ matrix coefficient against $e_i,e_j$ gives $a_{ij}b_{ij}$ because their supports are disjoint. The map $J:\C^k\to L^2G$ sending the standard basis to the $e_j$ is an isometry. For $a$, $JaJ^*$ has the same nonzero singular values as $a$; for every $X$, $\|J^*XJ\|_{S_p}\le\|X\|_{S_p}$ by the ideal norm inequality. The same statements hold for $J\otimes I_l$ at each matrix level. Continuity of $M$ and shrinking neighborhoods imply
\[
 b_{ij}\longrightarrow M(0,t_it_j^{-1}).
\]
In the finite-dimensional matrix space this convergence preserves the norm bound in \eqref{eq:external}, at every amplification. Finite corners exhaust $S_p(\ell^2\Gamma)$, so
\[
 \|S_{M|_\Gamma}\|_{\cb}\le\|T_M\|_{\cb}.
\]
Together with the already constructed constant-in-$v$ extension, this proves \eqref{eq:quotient} and Theorem~\ref{thm:image}.\hfill\qedsymbol

\begin{remark}
For this class of pairs, a completely bounded restriction estimate with optimal constant $C$ is equivalent to
\[
 \|T_m:L_p(\VN\Gamma)\to L_p(\VN\Gamma)\|_{\cb}
 \le C\|S_m\|_{\cb}\quad(m\in\mathrm{HS}_{p,\cb}(\Gamma)).
\]
One direction follows by extending $m$, the other by the preceding contraction. Thus restriction is exactly the reverse Fourier--Schur problem for $\Gamma$ in this realization. This is not a criterion for arbitrary subgroup pairs.
\end{remark}

\section{The continuous counterexample}
On the real projective line put
\[
 X_A=\{|x|>1\}\cup\{\infty\},\qquad X_B=\{|x|<1\}.
\]
For every nonzero integer $k$,
\[
 A^k(x)=x+2k\in X_A\quad(x\in X_B),\qquad
 B^k(x)=\frac{x}{2kx+1}\in X_B\quad(x\in X_A).
\]
For the second inclusion, $|2kx+1|\ge2|x|-1>|x|$ if $|x|>1$, and $B^k(\infty)=1/(2k)$. A reduced syllable word beginning and ending in the same factor sends the opposite domain into that factor's domain, and hence is not the identity. A word beginning in $A$ and ending in $B$ can be conjugated by an $A$ power to obtain this case, choosing an exponent that does not cancel the first syllable; the other case is symmetric. Single syllables are nontrivial. This proves freeness and also $-I\notin\Gamma$, since $-I$ acts trivially on the projective line. Discreteness follows from $\Gamma\subset\SL_2(\Z)$.

For $z\in\mathbf T\setminus\{\pm1\}$, Theorem~B2 of~\cite{GPPW} supplies the specific symbol $m_z(\gamma)=z^{|\gamma|}$ with
\[
 \|S_{m_z}\|_{\cb}<\infty,\qquad
 \|T_{m_z}:L_p(\VN\mathbf F_2)\to L_p(\VN\mathbf F_2)\|=\infty
\]
for every $1<p<\infty$, $p\ne2$. Take $z=i$ and apply Theorem~\ref{thm:image}. This proves Corollary~\ref{cor:failure}. At $p=2$, multiplication by the phase is isometric in both settings, as follows directly from Plancherel.\hfill\qedsymbol

The same construction works whenever a closed discrete determinant-one matrix group contains a free subgroup $H\simeq\mathbf F_2$. Extend its bad symbol by zero to $\Gamma$. The Schur matrix has blocks on the right cosets $Hg$, with a copy of $S_m$ in each block; pinching to those blocks is completely contractive, so the extension preserves its completely bounded norm. If the Fourier multiplier on $L_p(\VN\Gamma)$ were bounded, its restriction to the trace-preserving subgroup algebra $\VN H$ would be bounded, a contradiction. The ambient extension then gives another restriction counterexample.

Here is the contractivity used for the block extension. For a finite family of mutually orthogonal right-coset projections \(Q_1,\dots,Q_j\), set \(Q_0=I-\sum_{\nu=1}^jQ_\nu\). On the group Hilbert space let \(U_\varepsilon=\sum_{\nu=0}^j\varepsilon_\nu Q_\nu\), where the signs are independent and take values \(\pm1\) with equal probabilities. Each \(U_\varepsilon\) is unitary and
\[
 {\mathbb E}_\varepsilon U_\varepsilon XU_\varepsilon^*
   =\sum_{\nu=0}^jQ_\nu XQ_\nu,\qquad
 \Big\|\sum_{\nu=0}^jQ_\nu XQ_\nu\Big\|_{S_p}\le\|X\|_{S_p}.
\]
The inequality follows by averaging the equal norms of the unitary conjugates. Increasing the family of cosets gives the full block-diagonal conditional expectation by finite-corner approximation in \(S_p\). For \(t=h_1g\) and \(s=h_2g\) in a single right coset, \(ts^{-1}=h_1h_2^{-1}\); for points in distinct right cosets \(ts^{-1}\notin H\). Thus the zero extension of the symbol vanishes off these blocks. The diagonal Schatten norm is the \(p\)th root of the sum of the block Schatten norms to the \(p\)th power. Application of the same \(S_m\) on each block, and testing on the block \(H\), gives equality of the two multiplier norms. All these calculations hold with \(Q_\nu\otimes I_l\), which proves the corresponding completely bounded equality.

More generally, Theorem~\ref{thm:image} applies to a closed discrete subgroup of $\GL_d(\R)$ with $|\det\gamma|=1$: Lebesgue invariance and the same free proper action are all that its proof uses. An arbitrary closed discrete matrix subgroup embeds as
\[
 \gamma\longmapsto\operatorname{diag}(\gamma,(\det\gamma)^{-1})\in\SL_{d+1}(\R),
\]
with closed discrete image. A nondiscrete local field admits the same realization with $M_d(K)$ and additive Haar measure: the singular set is null, the determinant modulus is one, and a Borel transversal for the free proper countable action yields the identical matrix field. These statements are realization extensions, not embeddings of arbitrary nonamenable groups into matrix groups.

\section{Exact local conjugation overlap}\label{sec:overlap}
We now use the real free pair of Corollary~\ref{cor:failure}. For finite nonempty $F\subset\Gamma$, the quantities in~\cite[Definitions~1.1 and 3.10]{CJKM} are
\begin{align*}
 \delta_F(W)&=\frac{\mu(\bigcap_{s\in F}\Ad_{(0,s)}W)}{\mu(W)},\\
 \delta_F&=\sup_{\mathcal V}\liminf_{W\in\mathcal V}\delta_F(W),\qquad
 c(U)=\inf_{\substack{\varnothing\ne F\subset U\\F\ \mathrm{finite}}}\delta_F^{1/2},
\end{align*}
where $\mathcal V$ ranges over symmetric relatively compact neighborhood bases of the identity. Small enough neighborhoods lie in $V\times\{e\}$, where conjugation acts as $\alpha_s(v)=sv$.

The original action $\alpha$, like the dual action, is free and proper on the full-measure set $\GL_2(\R)$. Let $D'$ be its Borel fundamental domain. For a finite-measure neighborhood $W\subset V$, set
\[
 U_x=\{t\in\Gamma:\alpha_tx\in W\},\qquad x\in D'.
\]
Disintegration gives $\int_{D'}|U_x|\,dx=\mu(W)$, so $U_x$ is finite almost everywhere. Also
\[
 \mu\Big(\bigcap_{s\in F}\alpha_sW\Big)
 =\int_{D'}\Big|\bigcap_{s\in F}sU_x\Big|\,dx.
\]
Empty fibers contribute zero. Integrating the finite-set supremum proves
\begin{equation}\label{eq:upperdelta}
 \delta_F\le\sup_{\varnothing\ne U\subset\Gamma\ \mathrm{finite}}
 \frac{|\bigcap_{s\in F}sU|}{|U|}.
\end{equation}

For the reverse bound, fix such a finite $U$. Since $-I\notin\Gamma$, the central extension $\Gamma^{\pm}=\Gamma\cup(-\Gamma)$ is closed discrete and still acts freely and properly on $\GL_2(\R)$. There is a relatively compact nonempty open set $E\subset\GL_2(\R)$ whose translates under $\Gamma^{\pm}$ are pairwise disjoint. To obtain it, start with a relatively compact neighborhood of one invertible matrix. Only finitely many translates intersect its closure; freeness permits shrinking to remove each nonidentity intersection.

Set
\[
 W_0=\bigcup_{t\in U}(\alpha_tE\cup-\alpha_tE).
\]
Disjointness follows for both signs: if $\alpha_t E$ meets $\pm\alpha_u E$, then $E$ meets a translate by $\pm t^{-1}u$, which must be the identity by the choice of $E$. Thus every $\alpha_s W_0$ is the disjoint union of the same orbit pieces with indices in $sU$ and both signs. A point of the intersection belongs to exactly one orbit piece, whose index must lie in every $sU$, so
\[
 \bigcap_{s\in F}\alpha_sW_0=\bigsqcup_{t\in\cap_{s\in F}sU}
 (\alpha_tE\sqcup-\alpha_tE).
\]
Lebesgue invariance gives each piece volume $\mu(E)$. Disjointness yields the exact equalities
\[
 \mu(W_0)=2|U|\mu(E),\qquad
 \mu\Big(\bigcap_{s\in F}\alpha_sW_0\Big)
 =2\Big|\bigcap_{s\in F}sU\Big|\mu(E).
\]
The set $W_0$ is symmetric, open and bounded, but need not contain the origin. Add a symmetric Euclidean ball of measure at most $\varepsilon$. For $W_1=W_0\cup B(0,\rho)$,
\[
 \delta_F(W_1)\ge
 \frac{2|\bigcap_{s\in F}sU|\mu(E)}{2|U|\mu(E)+\varepsilon}.
\]
Dilations $r_jW_1$ form a nested neighborhood basis if $r_j\downarrow0$ is chosen recursively so that each next set lies in the ball contained in its predecessor. Scalar dilations commute with every $\alpha_s$ and scale all volumes by $r_j^4$, so their overlap ratio equals that of $W_1$. Let $\varepsilon\downarrow0$ and take the supremum over $U$. This proves equality in \eqref{eq:upperdelta} using genuine symmetric shrinking neighborhoods.

For its reciprocal expansion form, put
\[
 a_F=\inf_{\varnothing\ne W\subset\Gamma\ \mathrm{finite}}\frac{|F^{-1}W|}{|W|}.
\]
If $I=\bigcap_{s\in F}sU\ne\varnothing$, then $F^{-1}I\subset U$, whence $|I|/|U|\le a_F^{-1}$. An empty intersection satisfies the same bound. Conversely, given $W$, take $U=F^{-1}W$; then $W\subset\bigcap_{s\in F}sU$ and
\[
 \frac{|\bigcap_{s\in F}sU|}{|U|}\ge\frac{|W|}{|F^{-1}W|}.
\]
This proves \eqref{eq:expansion}.

\section{The free word-ball constant}
Let $q=2r-1$ for the free group $\mathbf F_r$. Its left Cayley graph is a $(q+1)$-regular tree. For a finite nonempty $U$, let $N$ be its external neighbor set and $k$ the number of components of the induced forest on $U$. There are $|U|-k$ internal edges and
\[
 (q+1)|U|-2(|U|-k)=(q-1)|U|+2k
\]
edges from $U$ to $N$. Keeping these and the internal edges gives a forest on $U\cup N$, so
\[
 (|U|-k)+(q-1)|U|+2k\le |U|+|N|-1.
\]
Rearranging yields $|N|\ge(q-1)|U|+k+1\ge(q-1)|U|+2$. Since $B_1U=U\sqcup N$, we get $|B_1U|\ge q|U|+2$. Applying this successively to the nonempty finite sets $B_jU$,
\[
 |B_{j+1}U|\ge q|B_jU|+2
 \ge q^{j+1}|U|+2\sum_{i=0}^{j}q^i .
\]
The base $j=0$ is the just-proved bound. Summing the geometric progression gives
\begin{equation}\label{eq:growth}
 |B_RU|\ge q^R|U|+2\frac{q^R-1}{q-1}.
\end{equation}
For the reverse asymptotic bound, $B_RB_n=B_{R+n}$ and
\[
 |B_n|=1+(q+1)\frac{q^n-1}{q-1},\qquad
 \frac{|B_{R+n}|}{|B_n|}\longrightarrow q^R.
\]
Hence the infimum expansion is $q^R$. Substituting $r=2$ in \eqref{eq:expansion} proves $\delta_{B_R}=3^{-R}$. Monotonicity in $F$ shows that the infimum defining $c(B_R)$ is attained by $F=B_R$. Finally $c(\Gamma)\le c(B_R)\to0$. This completes Theorem~\ref{thm:overlap}.\hfill\qedsymbol

\subsection{Finite exact arithmetic cross-check}
The accompanying \texttt{replay.py} checks the reduced-word model by using integer quadruples for matrices. With \(A^k=(1,2k;0,1)\) and \(B^k=(1,0;2k,1)\), a product of quadruples has entries
\[
 (a,b,c,d)(e,f,g,h)=(ae+bg,af+bh,ce+dg,cf+dh).
\]
In the abstract word model the product is concatenation followed by deletion of neighboring inverse letters. Each deletion preserves the represented matrix since the generator matrices have determinant one and the indicated inverse. For overlap checks the script uses exact group-word set products; inversion of the condition \(x\in\bigcap_{s\in F}sU\) is the finite test \(s^{-1}x\in U\) for every \(s\in F\). The tree cardinalities follow from the first shell \(2r\) and the \(2r-1\) choices at each subsequent letter. The archived run records \(99{,}547\) exact checks and \(4{,}373\) representatives through length seven. These finite checks verify instances of the matrix and combinatorial identities; the orbit, multiplier and arbitrary-radius conclusions use the preceding analytic proofs and the cited Fourier--Schur separation theorem, not a finite computational extrapolation.

\section*{Concluding remark}
The counterexample is a single continuous symbol on an explicit unimodular group. The free-group Fourier unboundedness is supplied by \cite[Theorem~B2]{GPPW}; the trace-preserving realization, quotient image and local-overlap computation above transfer it to the restriction pair. The construction uses a free proper dual action. Restriction for $\mathrm{PSL}_2(\Z)\subset\mathrm{PSL}_2(\R)$ and the general characterization of restriction pairs remain open in this argument.

\section*{Code availability}
The associated Lean formalization project is available at
\href{https://github.com/alizeisnotalice/PTZ-Lean}{github.com/alizeisnotalice/PTZ-Lean}.
The repository contains formalization work; the argument below uses the analytic proof and cited theorems. A build of the associated certificate or assembly layer is not a certification of the full analytic statement.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, proof development, computational checking, literature verification, editing and \LaTeX{} typesetting. The authors take full responsibility for the content of this paper.


\begin{thebibliography}{99}
\bibitem{GPPW} A. M. Gonz\'alez-P\'erez, J. Parcet, J. P\'erez Garc\'ia and S. Wang, \emph{Radial Schur multipliers on trees and the failure of Fourier--Schur transference}, preprint (2026). \href{https://arxiv.org/abs/2610.15881v1}{arXiv:2610.15881v1}, Theorem~B2 and Section~4.3.
\bibitem{CdS} M. Caspers and M. de la Salle, \emph{Schur and Fourier multipliers of an amenable group acting on non-commutative $L^p$-spaces}, Trans. Amer. Math. Soc. \textbf{367} (2015), no.~10, 6997--7013. \href{https://doi.org/10.1090/S0002-9947-2015-06281-3}{doi:10.1090/S0002-9947-2015-06281-3}; \href{https://arxiv.org/abs/1303.0135v2}{arXiv:1303.0135v2}, Theorem~4.2.
\bibitem{CPPR} M. Caspers, J. Parcet, M. Perrin and \'E. Ricard, \emph{Noncommutative de Leeuw theorems}, Forum Math. Sigma \textbf{3} (2015), e21. \href{https://arxiv.org/abs/1407.2449v1}{arXiv:1407.2449v1}, Theorem~A.
\bibitem{CJKM} M. Caspers, B. Janssens, A. Krishnaswamy-Usha and L. Miaskiwskyi, \emph{Local and multilinear noncommutative de Leeuw theorems}, Math. Ann. \textbf{388} (2024), no.~4, 4251--4305. \href{https://doi.org/10.1007/s00208-023-02611-z}{doi:10.1007/s00208-023-02611-z}, Definitions~1.1 and 3.10.
\end{thebibliography}
\end{document}